\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,graphicx}
\usepackage[a4paper,margin=28mm,headheight=14pt]{geometry}
\usepackage{fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{12344A}
\definecolor{link}{HTML}{006B69}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
 pdftitle={A half-order bound for locating-total domination in connected cubic graphs},
 pdfauthor={Maxim Tverdov}}
\newcommand{\lean}[1]{{\color{link}\small\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{\bfseries\color{ink} A half-order bound for locating-total domination in connected cubic graphs}
\author{Maxim Tverdov\\[3pt]\small Spacetime Research Lab\\
\small\href{https://orcid.org/0009-0007-7983-6175}{ORCID 0009-0007-7983-6175}}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We prove that every connected simple cubic graph on $n\ge 8$ vertices has a locating-total dominating set of size at most $n/2$. For a specified perfect matching, we characterize when such a set can take exactly one endpoint of each edge. When a perfect matching is unavailable, we reduce the problem to two choices at the root of a terminal piece. Their sufficiency admits a converse using three copies of the same piece. The main local argument compares two obstructions to selecting neighbouring vertices, in a common graph, and changes the matching on an alternating square. The general bound is formalized in Lean 4.
\end{abstract}

\section{A global bound and a local question}\label{sec:intro}

Let $G$ be a finite simple graph. Mark the vertices of a set $D$ and write
$T_D(v)=N_G(v)\cap D$ for the trace of $v$, using the open neighbourhood.
The set is \emph{locating-total dominating} (LTD) if every trace is nonempty and
the traces of distinct vertices outside $D$ are distinct. The minimum size of such a set is $\gamma_t^L(G)$.
A mark cannot support itself. Two marked vertices may have identical traces.

\begin{theorem}\label{thm:main}
If $G$ is connected and cubic and $n=|V(G)|\ge 8$, then
\[
                        \gamma_t^L(G)\le n/2 .
\]
\end{theorem}

Henning and L\"owenstein established the claw-free case and posed the cubic problem
\cite{HL,FM,CFHHW}. The order cut-off isolates the only small orders requiring attention.
In $K_4$ two omissions have the same trace, and in $K_{3,3}$ two omissions on the same side have the same trace.
These graphs require three and four marks respectively. In the triangular prism one triangle suffices.
These are all the connected cubic graphs of orders four and six, as is seen at order six by taking complements.
We impose no restriction on bridges or on vertices with identical open or closed neighbourhoods.

Foucaud and Henning used matching methods for ordinary location-domination in cubic graphs and explicitly distinguished the stronger total condition in their discussion of Problem~3 \cite{FM}.
The difference is already visible in a matching. Taking one endpoint per edge immediately dominates all omitted vertices.
It leaves open whether the marked vertices see other marks.
Consequently an ordinary locating-domination bound \cite{CHL,Cui} does not by itself prove Theorem~\ref{thm:main}.
The two-thirds problem for graphs without twins \cite{FH,CFHHW,Pal} has a different constant and a different domain.

\subsection{The boundary at a single bridge}

A \emph{terminal balloon} is a connected bridgeless graph $H$ with a specified root $r$ of degree two and every other vertex of degree three.
It arises on the terminal side of a bridge of a cubic graph. Its order is odd by the degree sum.
Write it as $2k+1$. Say that a set $S$ \emph{observes} a domain $U$ if every vertex in $U$ has a neighbour in $S$ and the traces of vertices in $U\setminus S$ are pairwise distinct.
Marks may lie outside $U$.

Our local task is to observe $V(H)\setminus\{r\}$ with at most $k$ marks in $H$ in either of the following states.
\begin{itemize}
\item In state $\mathrm{O}$ the root is omitted and has a marked neighbour in $H$.
\item In state $\mathrm{I}$ the root is marked. It alone may still need support from the other side of the bridge.
\end{itemize}
In state $\mathrm{O}$ separation of the root from other omissions is deferred to the lift.
The formal definitions are \lean{Observes} and \lean{TwoStates}.

Three copies explain why these states capture the local task exactly.
Related constructions using a common neighbour occur in work on total domination \cite{OW}.
Here the separation condition controls the cost of repairing a root.

\begin{proposition}\label{prop:star}
For any finite rooted simple graph $(H,r)$ of order $2k+1$, let $J$ consist of three disjoint copies joined at their roots to a new centre $z$ by three edges.
Then $J$ has an LTD-set of size at most $3k+2$ if and only if $H$ admits one of the two states.
\end{proposition}
\begin{proof}
Use the same local marks on all three arms, mark $z$, and mark the first root if necessary. This costs at most $3k+2$. The centre and first root support each other.
Every omitted vertex sees an internal mark, so equal traces would place the vertices in the same arm. Only a root sees $z$ there.
For nonroots, intersecting equal traces with the original local marks would violate local separation.

Conversely, restrict a solution to each arm. All nonroots are observed inside their own arm.
If an omitted root has no marked neighbour inside, then its trace is exactly $\{z\}$.
At most one root can have this defect. If it occurs, $z$ was marked, so we can add the defective root to its arm without increasing the sum of the three costs beyond the original total.
Adding a mark preserves the distinctions already present. Every repaired arm meets the state conditions apart from a possible size excess.
At least one costs at most $k$, since $3(k+1)>3k+2$.
This is \lean{Star.half_iff_state}.
\end{proof}

\subsection{A small example where the second state is essential}

Take triangles $1,3,5$ and $2,4,6$, join $3$ to $4$ and $5$ to $6$, and join a new root $0$ to $1,2$.
The marks $\{0,3,4\}$ give the four omitted nonroots the traces
$\{0,3\},\{0,4\},\{3\},\{4\}$ in order $1,2,5,6$.
The adjacent marks $3,4$ support one another. The root needs its external neighbour.

\begin{center}\includegraphics[width=0.63\linewidth]{example.pdf}\end{center}
\noindent\textbf{Three copies.} Mark the centre and the three indicated vertices on every arm.
There are ten marks among twenty-two vertices. The allowance is eleven.

To see optimality, the following finite local check has only $2^7$ subsets.
For each subset $S$ of size at most three, form the six intersections $N(i)\cap S$, $1\le i\le 6$.
Discard the subset if an intersection is empty or two omitted indices have equal intersections.
Every survivor has size three and avoids both $1$ and $2$.
The two assertions are proved by \lean{Seven.arm_min} and \lean{Seven.unsupported}.
Thus state $\mathrm{O}$ is impossible at this budget.
With the centre marked the three arms cost at least nine in total. Without the centre every root must see an internal mark, so each arm costs at least four.
This proves the exact optimum \lean{Seven.star_min}. The example is independent of the proof of the bound.

\subsection{Plan of the proof}

First we solve the case of a perfect matching. The support argument will also apply when some matched pairs have fixed choices.
We then prove that the obstructions left by a failed choice have a particularly simple form.
Two copies of a balloon give a cubic graph on which we can compare the failures at its two terminals with the same matching.
Changing one alternating square eliminates the remaining long paths.
The final local pattern admits state $\mathrm{I}$. If deleting the root exposes a bridge, we instead join two smaller choices.
Finally we lift a solution through a terminal balloon in a smallest counterexample.
The use of three copies in this last reduction preserves the order bound.

All Lean names in the text are relative to the namespace \texttt{CubicLTD}, except where explicitly qualified.
They identify the formal statements behind the argument. The proof uses Hall's marriage theorem and Tutte's perfect matching theorem \cite{Hall,Tutte}.

\section{Perfect matchings and support}\label{sec:matching}

Fix a perfect matching $M$ of a finite simple cubic graph $G$. Write $\bar u$ for the mate of $u$.
Call the pairs \emph{columns} and the edges outside $M$ \emph{residual edges}.
A transversal marks one endpoint of each column. Two columns are linked when two residual edges give a bijection between them.
Each of those edges is a \emph{rail}. Thus $uv$ is a rail if it is residual and $\bar u\bar v$ is an edge.
Write $\ell(u)$ for the connected component of $u$ in the rail graph, called its lane, and $[u]=\ell(u)\cup\ell(\bar u)$ for its block.
Mating interchanges the lanes. They are either disjoint or identical.
The latter possibility is a \emph{flip}. A block consisting of an isolated column is \emph{ordinary}.

\begin{lemma}\label{lem:rails}
In the absence of a flip one can prescribe one endpoint per block, or fewer, and extend the prescriptions to a transversal which follows every rail, that is, marks both ends or neither. It distinguishes every two omitted vertices.
Every selected vertex in a nonordinary block has a selected neighbour.
\end{lemma}
\begin{proof}
Choose the lane of the prescribed vertex in each prescribed block and either lane elsewhere.
Each nonordinary lane contains a rail at every vertex.
If two distinct omitted vertices $u,v$ had equal traces, each would see both marked mates.
The edges $u\bar v$ and $\bar u v$ would be rails with opposite statuses at their ends.
See \lean{Pairing.propagate_iff} and \lean{Transversal.collision}.
\end{proof}

A \emph{supply} on a set $A$ of blocks selects at most one original vertex per block of $A$, covers every ordinary block of $A$, and gives every selected vertex a selected neighbour.
An \emph{assisted supply} allows vertices in a specified set $L$ to dispense with the last requirement.
No block outside $A$ is used. The members of $L$ specify help at individual endpoints.
Two supplies on disjoint domains combine by union.
A perfect matching of blocks gives a supply by choosing the ends of one real edge for each matched pair of blocks.

For disjoint block sets $Y,Z$ let $e(Y,Z)$ count real edges between them.
Put $d(Y)=e(Y,Y^c)$ and let $i(Y)$ count edges between distinct blocks in $Y$, once per edge.
We use the simple block graph for matchings and Hall neighbours, and count edges with multiplicity for cuts.
Every block has even boundary at most four. Indeed, for $m$ columns in a block, the links of a spanning tree on the columns already use $2(m-1)$ internal residual edges out of the $4m$ residual incidences.
Thus $d(Y)+2i(Y)\le 4|Y|$, with equality for ordinary blocks throughout.
Two ordinary blocks have at most two edges between them. A double shares an original endpoint at exactly one end, since disjoint edges would form a link.
See \lean{Pairing.cut_even_all} and \lean{Pairing.cut_single_le}.

\subsection{A small cut supplies itself}

Call a set of blocks factor-critical if deleting any one block leaves a perfect matching of the remaining blocks. We use this term for nonempty odd sets only.

\begin{lemma}\label{lem:small}
An odd factor-critical set $Q$ of ordinary blocks with $d(Q)\le 2$ has a supply.
\end{lemma}
\begin{proof}
Take a nonempty inclusion-minimal $X\subseteq Q$ with $d(X)\le 2$.
Every nonempty proper subset of $X$ has boundary at least four.
A singleton has four exits and a pair has at least four, so $|X|\ge 3$.
If there are two exits, they are at distinct blocks, for otherwise deleting their common block leaves at most two exits.
For $U\subseteq X$ nonempty, suppose $f$ disjoint nonempty sets in $X\setminus U$ have no neighbours elsewhere in $X$ except in $U$ and within themselves. Then
\begin{equation}\label{eq:atom}
 4f+2i(U)+2e(U,X^c)\le 4|U|+d(X).
\end{equation}
Indeed, these sets consume at least $4f$ boundary edges. At most $4|U|-2i(U)-e(U,X^c)$ go into $U$ and at most $d(X)-e(U,X^c)$ go outside $X$.
This is \lean{Pairing.atom_count}.

If $X$ is proper in $Q$, both exits lead into $Q\setminus X$.
A factor-critical graph is connected and has no bridge. A component of even order would have odd order after an internal deletion, and two odd components cannot both be repaired by one deletion.
For a bridge, deleting its endpoint on the even side would strand the odd side.

Suppose first that $|X|$ is even. Let $uv$ be an exit to $Q\setminus X$ with $[u]=x$ in $X$. A perfect matching of $Q\setminus\{[v]\}$ uses no exit, since at most one remains and the number used must be even.
Retain the exterior matching. The other residual edge at $u$ is $uw$ with $[w]=y$ inside $X$.
The blocks $X\setminus\{x,y\}$ have a perfect matching. Otherwise Tutte gives a separator $T$ there and at least $|T|+2$ odd components, by parity.
In \eqref{eq:atom} use $U=T\cup\{x,y\}$. We have $i(U)\ge 1$ and $e(U,X^c)\ge 1$, impossible.
The two edges $uv,uw$ use just one vertex of their common block.
Together with the two matchings this supplies $Q$.

Now suppose $|X|$ is odd. Choose a block $x$ with an exit if possible, and any block otherwise.
A matching of $Q\setminus\{x\}$ again uses no exit by parity. Keep its part outside $X$.
Take $u$ in $x$ with both residual edges $uv,uw$ internal to $X$, and write $y=[v]$.
Let $vz$ be the other residual edge at $v$.
For $R=X\setminus\{x,y\}$ we claim that some $s\in R\cap\{[w],[z]\}$ leaves $R\setminus\{s\}$ perfectly matchable.

If not, adjoin a vertex to $R$ joined precisely to the allowed choices of $s$.
This even graph has no perfect matching. Tutte gives a separator and at least two more odd components than separator vertices.
Erase the extra vertex from the separator or its component, keeping all nonempty remainders of the odd components.
This gives a separator $T$ in $R$ and $f\ge |T|+1$ nonempty separated sets.
Equality requires the extra vertex to have been a singleton component, so all allowed choices then lie in $T$.
This is \lean{choice_or_witness}.

Apply \eqref{eq:atom} with $U=T\cup\{x,y\}$.
We have $2e(U,X^c)\ge d(X)$ by the choice of $x$ and $i(U)\ge 1$.
It follows that $f=|T|+1$. Hence $[w]\in U$, and $[z]\in U$ whenever $[z]\in X$.
In that event the three distinct edges $uv,uw,vz$ give $2i(U)\ge 6$, a contradiction.
Otherwise $2i(U)\ge 4$ and the exit at $y$ gives $2e(U,X^c)\ge d(X)+2$, also impossible.
The claimed $s$ now gives two edges with a common endpoint at $u$ or $v$ and a matching on the other blocks.
The argument counts actual edges, including when their block pairs coincide.
The parity cases are \lean{Pairing.even_edge}, \lean{Pairing.odd_choice} and \lean{Pairing.supply_small}.
\end{proof}

\subsection{A certificate for failure}\label{sec:certificate}

Let $\lambda$ count the edges directed from a vertex in a block of $A$ to a block outside $A$ for which the source vertex does not belong to $L$.
These are the \emph{losses}. Count each such edge separately.

\begin{lemma}\label{lem:certificate}
If $A$ has no assisted supply, there are an attachment set $T\subseteq A$ and a family $\mathcal F$ of disjoint odd factor-critical regions in $A\setminus T$ with $|\mathcal F|>|T|$. Each region consists entirely of ordinary blocks, contains no helpful vertex and has no assisted supply. Its only neighbours in $A$ outside itself lie in $T$. Moreover
\[
 4|\mathcal F|\le\sum_{Q\in\mathcal F} d(Q)\le 4|T|+\lambda .
\]
The certificate can be chosen with $|\mathcal F|=|T|+1$ and with every nonempty $S\subseteq T$ adjacent to at least $|S|+1$ distinct members of $\mathcal F$.
\end{lemma}

\begin{proof}
First partition the induced block graph on $A$ into a separator $B$ and odd factor-critical regions with no edges between regions, so that Hall's condition holds from $B$ to the regions.
Here is a direct construction.
Maximize the number of odd components after deletion of $B$ minus $|B|$, breaking ties by maximizing $|B|$.
There are no even components, since moving one of their vertices into $B$ would create at least one odd component.
If removing $x$ from an odd component left no perfect matching, Tutte and parity would yield a set $W$ in the remainder whose deletion leaves at least $|W|+2$ odd components there.
Adding $W$ and $x$ to $B$ would preserve or improve the objective while enlarging $B$.
Finally, returning any $S\subseteq B$ to the graph destroys at most the odd components touching $S$. If there were fewer than $|S|$ such components the objective would improve.
This proves the partition and the Hall condition. The formal construction optimizes separated odd families with the same tie break, see \lean{exists_barrier} and \lean{exists_partial_barrier}.

Call a region hard if it has no assisted supply.
If Hall's condition also held from the hard regions to $B$, one matching of the incidence graph could cover both $B$ and all hard regions.
Indeed start with a matching covering the hard regions. Augment to maximum size, keeping all previously covered vertices covered. Hall in the first direction makes that size $|B|$.
For each matched pair choose a real edge and perfectly match the remaining blocks of its region. Supply every unmatched region separately.
This contradicts failure. See \lean{assign_partial}.

A Hall violation gives a family $\mathcal F$ of hard regions larger than its neighbourhood $T$ in $B$.
A nonordinary block could be left unused with the rest of its region perfectly matched.
A helpful vertex could be selected with the rest of its region perfectly matched.
Neither occurs. By Lemma~\ref{lem:small} and evenness, each region has at least four exits. All exits go to $T$ or count as losses, giving the displayed bounds.

Minimize $|T|+|\mathcal F|$ among certificates satisfying the stated structural conditions and strict deficiency.
A gap greater than one allows a region to be dropped.
If a nonempty $S\subseteq T$ touches at most $|S|$ regions, remove $S$ and those regions.
The remaining family is still deficient and still has the required separation.
Both reductions contradict minimality. See \lean{Pairing.certificate}, \lean{Pairing.Obstruction.bounds} and \lean{Pairing.minimal_certificate}.
\end{proof}

Thus at most three losses guarantee an assisted supply. At four losses every incidence available at $T$ and every loss must be used.
At most five losses force each region to have boundary four by evenness.
The implication starts with failure of this particular construction. It does not exclude a different LTD-set.
See \lean{Pairing.three_losses}, \lean{Pairing.Obstruction.four} and \lean{Pairing.Obstruction.five}.

\subsection{The prescribed matching}

\begin{theorem}\label{thm:prescribed}
In a connected simple cubic graph of order $2m\ge 8$, a perfect matching $M$ has an LTD transversal unless the graph is a M\"obius ladder with $M$ as its rungs. In that case no such transversal exists, but the graph still has an LTD-set of size $m$ whose cut contains a different perfect matching.
\end{theorem}
\begin{proof}
Take all blocks, with no help. There are no losses, so there is a supply.
This is also proved directly as \lean{Pairing.universal_supply}.
If there is no flip, Lemma~\ref{lem:rails} extends the supply. Marked vertices in ordinary blocks have support by construction and omitted vertices see their mates.

Between two columns the linking bijection is unique, since two different bijections would give a $K_4$ component.
The graph of links has maximum degree two. A flip needs a cycle of links, and a cycle uses all residual incidences of its columns, so it spans $G$.
Labelling rows successively, only the closing link swaps rows. This is exactly the ladder with its rung matching.
In any transversal some link is inconsistent. The two marked vertices there face omitted endpoints across the link.
If supported, both marks must have support across their other links.
Then the two omissions at the inconsistent link see exactly the same two marks.

Number the columns $0,\ldots,m-1$ with the swap on the closing link.
For even $m$ mark both vertices of every even column. Each omission sees the two adjacent full columns. The column pairs are distinct except when $m=4$, where one omitted column sees equal row labels and the other sees opposite labels.
For odd $m$ fill columns $0,2,\ldots,m-3$ and mark just the first vertex of column $m-1$.
This last mark sees a mark in column zero. Earlier empty columns see distinct pairs of full columns, with the two rows distinguished.
The omissions of column $m-2$ see different marks in $m-3$ and at most one also sees the last mark.
The last omission sees its mate and a vertex of column zero.
In both cases match each full column across to its following empty column, and use the last rung if $m$ is odd.
See \lean{prescribed_matching}, \lean{perfect_matching_cut} and \lean{half_of_perfect}.
\end{proof}

\section{Hard odd shores with four exits}\label{sec:shore}

A residual certificate can contain a whole factor-critical region as one
member of its hard family. We will show that a member with exactly four
exits consists of a single ordinary block. The proof applies the residual
certificate a second time, inside the region. Counting the edges at two
prescribed blocks forces every member of the new family to have exactly
four exits again. This gives an induction on the number of blocks.

Throughout this section, $G$ is a finite simple cubic graph with a fixed
perfect matching $M$. Write $\bar u$ for the mate of $u$ and $[u]$ for
its block. An ordinary block consists of the two endpoints $u,\bar u$ of
one matching edge. Each endpoint has two further incidences, both leading
to other blocks. A supply chooses at most one original endpoint per block,
meets every ordinary block in its domain, and gives each chosen endpoint a
chosen neighbour. An internal supply uses only endpoints in the indicated
blocks. Thus a perfect matching of blocks gives an internal supply by
choosing the two endpoints of a real edge for each matched pair. Supplies
on disjoint sets of blocks can be combined.

We count real edges with multiplicity. For disjoint block sets $B,E$ let
$e(B,E)$ count edges between them, and put $d(B)=e(B,B^c)$, where the
complement is taken in the full set of blocks. An exit of $B$ is one of
these edges. Write $i(B)$ for the number of edges joining two distinct
blocks of $B$, counted once each. Matchings and neighbour sets use the
underlying simple graph of blocks.

Call $X$ a \emph{hard shore} if it consists of ordinary blocks, has odd
cardinality, satisfies $d(X)=4$, and has the following two properties.
For each $x\in X$ the blocks of $X\setminus\{x\}$ have a perfect matching,
and $X$ has no internal supply. These are the hypotheses of
\lean{Pairing.HardShore}. The ambient graph of blocks need not be
four-edge-connected.

\subsection{Two restrictions inside a hard shore}

\begin{lemma}\label{lem:shore-restrictions}
Let $X$ be a hard shore.
\begin{enumerate}
\item Every nonempty $Y\subseteq X$ satisfies $d(Y)\geq 4$.
\item If $[u]\in X$ and $uv,uw$ are distinct real edges with
$[v],[w]\in X\setminus\{[u]\}$, then $[v]\ne[w]$.
\end{enumerate}
\end{lemma}

\begin{proof}
All cuts of ordinary blocks are even, by summing the four incidences per
block and subtracting twice the number of internal edges. If the first
claim fails, choose an inclusion-minimal nonempty $Z\subseteq Y$ with
$d(Z)\leq 2$. This is an atom for the small-cut argument. We recall the
assembly here, using the earlier atom results
\lean{Pairing.odd_atom} and \lean{Pairing.even_edge} without repeating
their internal matching proofs.

If $|Z|$ is odd, delete a block of $Z$ incident with an exit, or any block
of $Z$ if there are no exits. In the perfect matching of the remaining
blocks of $X$, at most one real edge across the cut of $Z$ is available.
The even set $X\setminus Z$ must use an even number of crossing edges,
hence none. Combine its matching with the internal supply of the odd atom.

If $|Z|$ is even, first delete any block of $Z$. A perfect matching after
this deletion must cross from the odd remainder of $Z$ to $X\setminus Z$.
Choose such an edge $uv$ with $[u]\in Z$ and $[v]\in X\setminus Z$.
Now take a fresh perfect matching after deleting $[v]$ instead.
At most one crossing edge remains available, and parity forces this
matching to restrict to a perfect matching of
$(X\setminus Z)\setminus\{[v]\}$. The other nonmatching edge $uw$ at
$u$ has $[w]\in Z$, since an atom has at most one exit at any block
(\lean{Pairing.atom_exit_le}). The even-atom result matches
$Z\setminus\{[u],[w]\}$. The three endpoints $v,u,w$ support one
another on the three uncovered blocks. Both parity cases contradict
hardness, proving the first claim as in \lean{Pairing.HardShore.lower}.

For the second claim, suppose $[v]=[w]=y$ and put $x=[u]$. The two
distinct neighbours $v,w$ are all the endpoints of $y$. Match
$X\setminus\{x\}$ perfectly and let $z$ be the partner of $y$.
Choose a real edge for $yz$. Its endpoint in $y$ is adjacent to $u$,
so adding $u$ supplies $x$ as well. The other matched pairs are unchanged.
This contradicts hardness and proves \lean{Pairing.HardShore.no_double}.
\end{proof}

\subsection{Extending a pair of edges at one endpoint}

For disjoint sets of blocks $B,E$ and $J\subseteq B$, denote by $N_E(J)$
the set of distinct neighbours of $J$ in $E$. Say that $B$ has strict
Hall surplus into $E$ if $|N_E(J)|\geq |J|+1$ for every nonempty
$J\subseteq B$. A pair of edges from a block to two distinct neighbours
is \emph{compatible} if both edges use the same original endpoint at
their common block.

\begin{lemma}\label{lem:shore-centres}
Suppose $B$ is nonempty, $|E|=|B|+1$, and $B$ has strict Hall surplus
into $E$. If each block of $B$ has a compatible pair into $E$, then
$B\cup E$ has an internal supply.
\end{lemma}

\begin{proof}
Abbreviate $N_E$ to $N$. Call a nonempty $J\subseteq B$ tight if
$|N(J)|=|J|+1$. The whole of $B$ is tight. Choose a tight set $J$ of
minimum size, a block $x\in J$, and a compatible pair from $x$ to
$y,z\in E$. These edges supply the three blocks $x,y,z$.

Suppose the remaining two sides cannot be matched to one another.
They have equal size, so Hall's theorem gives a nonempty
$K\subseteq B\setminus\{x\}$ with
$|N(K)\setminus\{y,z\}|<|K|$. Strict surplus then forces $K$ to be
tight and both $y,z$ to lie in $N(K)$. This is the obstruction used in
\lean{Pairing.failed_pair}. Applying strict surplus to $J\cup K$ gives
\[
  2\leq |N(J)\cap N(K)|
    = |J|+|K|+2-|N(J\cup K)|
    \leq |J\cap K|+1 .
\]
Thus $J\cap K$ is nonempty. Its neighbourhood lies in $N(J)\cap N(K)$,
so strict surplus makes $J\cap K$ tight. It omits $x$, contradicting
minimality. The desired matching therefore exists. Combining it with
the three supplied blocks proves \lean{Pairing.strict_centres}.
\end{proof}

In particular, suppose $B,E\subseteq X$ for a hard shore $X$ and the
size and surplus conditions of Lemma~\ref{lem:shore-centres} hold, with
$B$ nonempty. If $B\cup E$ has no internal supply, some $t\in B$ has
at least two incidences going outside $E\cup\{t\}$. Indeed, if each
$t$ has at most one such incidence, at least one of its two original
endpoints sends both nonmatching edges into $E$. Their destinations are
distinct blocks by Lemma~\ref{lem:shore-restrictions}. This provides
the compatible pairs at every centre. We will use this consequence,
\lean{Pairing.HardShore.centres}, twice.

\subsection{The internal trial and its cut count}

\begin{theorem}\label{thm:shore-singleton}
Every hard shore consists of one block.
\end{theorem}

\begin{proof}
We proceed by strong induction on $|X|$. Suppose $X$ is a hard shore
with $|X|>1$, and assume the conclusion for smaller shores. Choose
$x\in X$ maximising
\[
  m=e(\{x\},X^c).
\]
We have $m\geq 1$. Choose a real edge $uv$ with $[u]=x$ and
$[v]=y\in X\setminus\{x\}$ as follows. If $m=1$, take $u$ opposite
the endpoint of the unique exit at $x$. Both nonmatching edges at $u$
then stay in $X$, and we may take either. If $m\geq 2$, delete a block
of $X$ other than $x$ and use any real edge representing the partner
of $x$ in a perfect matching after that deletion. This constructs the
trial of \lean{Pairing.HardShore.trial}.

Prescribe $u$ and $v$ as selected. On the residual blocks
$A=X\setminus\{x,y\}$ take as helpful endpoints
$L=N_G(u)\cup N_G(v)$, with only endpoints in $A$ relevant.
Any assisted supply on $A$ would extend to an internal supply on $X$
by adjoining $u,v$. They support one another and provide all the
promised help. Therefore the trial fails
(\lean{Pairing.HardShore.trial_fails}).

Take a minimal residual certificate with attachments $T$ and hard
family $\mathcal F$. Set
\[
  U=T\cup\{x,y\},\qquad D=\bigcup_{Q\in\mathcal F}Q,\qquad
  C=X\setminus(U\cup D).
\]
The sets $U,D,C$ partition $X$. Minimality gives
$|\mathcal F|=|T|+1$ and strict Hall surplus from $T$ into the family,
where a block touches a member if it has a neighbour there.
Every $Q\in\mathcal F$ is odd, ordinary and factor-critical, has
$d(Q)\geq4$, and admits no assisted supply. No endpoint in any such
$Q$ is helpful. By separation, no edge joins different members of
$\mathcal F$ or joins a member to $C$.

For this trial put
\[
  b=e(U,X^c),\qquad K=d(C)+2i(U)+2b .
\]
We claim
\begin{equation}\label{eq:shore-budget}
  \sum_{Q\in\mathcal F}d(Q)+K\leq 4|T|+12,
  \qquad K\geq8 .
\end{equation}
For the upper bound, separation gives
$\sum_Q d(Q)+d(C)\leq d(X\setminus U)$, including the case $C=\varnothing$.
This is the counting step \lean{Pairing.sum_with_rest}. The cut
identities
\[
 d(X\setminus U)+2b=d(U)+d(X),\qquad
 d(U)+2i(U)=4|U|
\]
give the bound because $d(X)=4$ and $|U|=|T|+2$.
The coefficient two on $b$ accounts for edges counted in both
$d(U)$ and $d(X)$ that miss $X\setminus U$ altogether.

For the lower bound, $uv$ contributes one edge to $i(U)$ and $b\geq m$.
If $C$ is nonempty, Lemma~\ref{lem:shore-restrictions} gives $d(C)\geq4$,
which suffices. Suppose now $C$ is empty. Every neighbour of $u$ or $v$
whose block belongs to $X$ lies in a block of $U$, since its endpoint
would be helpful in $D$. Let $vz$ be the nonmatching edge at $v$
other than $vu$.
\begin{itemize}
\item If $m=1$, the other nonmatching edge $uw$ at $u$ stays in $X$,
hence in $U$. If $[z]\in X$, the three distinct real edges
$uv,uw,vz$ give $i(U)\geq3$ and $b\geq1$. If $[z]\notin X$, we have
$i(U)\geq2$ and $b\geq2$, since the exit at $y$ is additional to the
one at $x$.
\item If $m\geq2$ and $[z]\in X$, then $i(U)\geq2$ and $b\geq2$.
If $[z]\notin X$, then $i(U)\geq1$ and $b\geq3$.
\end{itemize}
In every case $K\geq8$. This proves both inequalities of
\lean{Pairing.Trial.paid}.

Since $\sum_Q d(Q)\geq4|\mathcal F|=4|T|+4$, equality is forced
throughout \eqref{eq:shore-budget}. In particular
\[
 K=8,\qquad d(Q)=4\quad(Q\in\mathcal F).
\]
Each $Q$ is a proper subset of $X$, as it omits $x,y$. An internal
supply would also be an assisted supply, so each $Q$ is itself a hard
shore. The induction hypothesis makes every $Q$ a singleton.

\subsubsection*{Surplus in the two directions}

We may now identify the members of $\mathcal F$ with the blocks of $D$
(\lean{Pairing.MinimalObstruction.thin}). The set $D$ is independent,
all its neighbours in $X$ belong to $U$, and
\[
 |D|=|T|+1,\qquad |U|=|D|+1 .
\]
The strict surplus from $T$ is now into $D$. A second strict surplus,
from $D$ into $U$, follows from factor-criticality of $X$. For every
$h\in U$, a perfect matching of $X\setminus\{h\}$ must match all
of $D$ into $U\setminus\{h\}$. For nonempty $J\subseteq D$ this first
gives a neighbour in $U$. Taking that neighbour as $h$ then gives
$|N_U(J)|\geq |J|+1$. Moreover the matching uses all of
$U\setminus\{h\}$ for $D$, leaving a perfect matching of $C$.
Consequently $D\cup U$ cannot have an internal supply, since it would
combine with this matching to supply $X$. These two conclusions are
\lean{Pairing.HardShore.surplus}.

As $D$ is nonempty, the consequence of Lemma~\ref{lem:shore-centres}
gives a block $t\in D$ with at least two incidences outside
$U\cup\{t\}$. Both leave $X$. Maximality of $m$ gives at least two
exits at $x$ as well. Since $x\ne t$ and $d(X)=4$, these two blocks
have exactly two exits each and no other block has any. Now $b\geq2$,
$i(U)\geq1$ and $K=8$ imply $d(C)\leq2$ and $i(U)\leq2$.
Lemma~\ref{lem:shore-restrictions} forces $C=\varnothing$.

It remains to justify using the other strict surplus even when $T$
might initially have been empty. Return to the edge $vz$ at $v$.
Its block of origin $y$ is neither $x$ nor $t$, so $[z]\in X$.
Helpfulness excludes $[z]\in D$. Also $[z]\ne y$, and the two
edges $vu,vz$ have distinct destination blocks by
Lemma~\ref{lem:shore-restrictions}. Hence $[z]\ne x$, proving that
$[z]\in T$.

The blocks of $T\cup D$ have no internal supply, since adjoining
the pair $u,v$ would supply all of $X$. Apply the consequence of
Lemma~\ref{lem:shore-centres} to $T$ into $D$. It gives an attachment
$s\in T$ with at least two incidences outside $D\cup\{s\}$. Neither
leaves $X$, so both go to other blocks of $U$. Together with $uv$,
which misses $s$, they give at least three real edges internal to $U$.
This contradicts $i(U)\leq2$ and completes the induction.
The final argument is \lean{Pairing.HardShore.finish}, assembled with
the induction in \lean{Pairing.shore_singleton}.
\end{proof}

\begin{proposition}\label{prop:shore-certificate}
For any residual certificate on $A$ with helpful endpoints $L$ and at
most five lost incidences, every member of $\mathcal F$ is a singleton.
\end{proposition}

\begin{proof}
The certificate bounds give
\[
 4|\mathcal F|\leq\sum_{Q\in\mathcal F}d(Q)\leq4|T|+5,
 \qquad |\mathcal F|>|T|.
\]
Thus $|\mathcal F|=|T|+1$. Each cut is even and at least four,
so no cut can use the one remaining unit of slack. Every member has
boundary four, as in \lean{Pairing.Obstruction.five}. Each is ordinary,
odd and factor-critical, and the absence of an assisted supply excludes
an internal supply. Theorem~\ref{thm:shore-singleton} applies to each
member separately. This proves \lean{Pairing.Obstruction.singletons}
for arbitrary certificates, including those that are not minimal.
\end{proof}

\section{The two copies and a prescribed terminal}\label{sec:activation}

Return to a terminal balloon $H$ of order $2k+1$, with root $r$, neighbours $a,b$ and interior $P=H-r$.
Our goal is to observe the nonroots using at most $k$ marks, with the root selected or reached.

\subsection{Matchings in the interior}

In a bridgeless graph, an even set of vertices of degree three whose boundary has size less than six has a perfect matching in its induced graph.
Indeed, otherwise a Tutte separator $T$ leaves at least $|T|+2$ odd components.
Each has positive odd boundary in the whole graph and no boundary of size one.
Together they require at least $3|T|+6$ edges, but at most $3|T|$ enter the separator and fewer than six leave the set.
Apply this to $V(P)$ and also to $V(P)\setminus\{a,b\}$. Their boundaries have size two and at most four respectively.
Thus $P$ has a perfect matching, which may be required to contain $ab$ when this edge exists.
See \lean{pm_off_small_cut} and \lean{adjacent_terminal_pairing}.

Join two disjoint copies of $H$ by an edge between their roots, producing a connected simple cubic graph $G$.
Use matchings containing the new bridge, with the choices inside the two copies of $P$ initially identical.
This graph has at least ten vertices by simplicity and parity. The root column is ordinary, as the bridge cannot be in a square.
There is no flip, since a flip would give a spanning cycle of links.
By Theorem~\ref{thm:prescribed} there is an LTD transversal.
In the copy whose root was omitted, the restriction to $P$ is already an LTD-set of size $k$.
Indeed, the nonroots see no external marks and their traces have not changed.
If $a,b$ were matched to one another, the restriction meets $\{a,b\}$, giving state $\mathrm{O}$.
See \lean{autonomous} and \lean{triangle_O}.

The difficulty is that with $a,b$ nonadjacent both might be omitted. We may change all the marks, and also the matching. The two copies will now have distinct roles.
Use $r,a,b$ for the vertices of the first copy, so that $\bar r$ is the other root.
A permission set $\Lambda$ contains the second copy. We want a transversal following every rail, omitting $r$, marking $a$, and providing support to every mark outside $\Lambda$.
We call this \emph{reaching} $a$. In the first copy, restriction to $P$ then marks exactly $k$ vertices, including $a$.
All omissions in $P$ see their mates. The rail argument distinguishes them and all required supports stay in $P$, since $r$ is omitted.
This is \lean{Double.choose}. We use three permission sets.
\begin{itemize}
\item With $a$ also permitted, we seek an \emph{assisted choice}. The selected $a$ alone in $P$ may need external support.
\item With $b$ also permitted, we seek a \emph{directed choice}. Only $b$, and only if marked, may need external support in $P$. This choice is required when $P$ has no bridge.
\item With no permissions in $P$, reaching either terminal gives state $\mathrm{O}$.
\end{itemize}

\subsection{Counting the losses of a prescribed choice}

Fix seeds in distinct blocks and mark the entire lane of each seed.
Let $A$ consist of the other blocks. An endpoint in $A$ is helpful if it is in $\Lambda$ or is adjacent to a mark on a fixed lane.
Assume each fixed mark has support among the fixed marks or belongs to $\Lambda$.
An assisted supply on $A$ suffices. Choose the indicated lanes and complete other blocks arbitrarily.
All choices are compatible. The nonordinary lanes support themselves, while the selected endpoints in ordinary blocks have the required support or permission.
See \lean{Pairing.activate} and \lean{Pairing.fixed_lit}.

For a seed $x$ let $C(x)$ consist of ordered residual edges entering the omitted lane $\ell(\bar x)$ from outside that lane.
Since the residual graph is 2-regular, a rail-connected lane on $m$ vertices contains at least $m-1$ internal residual edges and has at most two residual edges leaving it.
Thus $|C(x)|\le 2$. Every loss belongs to some $C(x)$ because a crossing edge cannot be a matching edge, and an edge into a marked lane would make its source helpful.
See \lean{Pairing.charge_le} and \lean{Pairing.loss_charge}.

Prescribe $\bar r,a$. If $a$ is permitted or on a nontrivial lane, the fixed marks meet the support requirement.
Of the two potential losses entering the lane of $r$, only $(b,r)$ can remain, since $a$ is in a fixed block.
There are therefore at most three losses. Lemma~\ref{lem:certificate} completes the choice.
This proves the assisted assertion and also shows that any failure to reach $a$ forces $[a]$ to be ordinary.
See \lean{Pairing.Anchor.assisted} and \lean{assisted_choice}.

Suppose now that $P$ has no bridge.
The blocks of the first interior form a set $X$ with exactly two exits, $ar,br$.
No rail can link an interior column to the ordinary root column or to the second copy.
For any subset $K\subseteq X$ containing $[a]$ but excluding $[b]$, the cut contains $ar$ and has even size.
Size two would leave exactly one edge across the corresponding cut of $P$, a bridge.
Thus $d(K)\ge 3$ and the same holds in reverse.
These are the side conditions in \lean{Double.side}.

If reaching $a$ fails, let $c$ be its residual neighbour other than $r$.
We have $[c]\in X$ and $[c]\ne[a]$, since $[a]$ is ordinary and $ac$ is residual.
Prescribe $\bar r,a,c$. The last two support one another.
The residual domain has no assisted supply, since a supply would reach $a$.
Its losses belong to $\{(b,r)\}\cup C(a)\cup C(c)$, hence number at most five.
Use a minimum certificate from Lemma~\ref{lem:certificate}.
We have obtained exactly the stalled choice used below, by \lean{Pairing.Side.stall}.
Each hard region consists of one ordinary block by the preceding four-exit argument.
This implication uses failure to reach $a$ for the fixed matching. It does not infer such failure from a failed prescription.

\section{Comparing two stalled choices}\label{sec:overlay}

Work in a finite simple cubic graph \(G\) with a fixed perfect matching
\(M\). Both choices below use the same matching. For two nonadjacent
terminals we shall show that for two stalled choices on the same side, their mates are
adjacent. Moreover, the remaining residual edge at each mate must
return to a particular lane. To prove this, we compare the two
certificates even where their block sets differ.

\subsection{The two choices and their certificates}

Write \(\bar u\) for the mate of \(u\), \([u]\) for its block and
\(\ell(u)\) for its lane, the endpoints reachable from \(u\) along rails.
An ordinary block consists of one matched pair. A residual edge is an
edge of \(G\) outside \(M\). Write \(\mathcal B\) for the set of blocks.
For disjoint block sets \(Y,Z\), let
\[
  I(Y,Z)=\{(u,v):uv\in E(G),\ [u]\in Y,\ [v]\in Z\},
  \qquad e(Y,Z)=|I(Y,Z)|.
\]
Complements are in \(\mathcal B\). Thus \(d(Y)=e(Y,Y^c)\).
Let \(j(Y)=2i(Y)\) count ordered adjacent pairs with both blocks in \(Y\)
and the blocks distinct. Each internal edge between distinct blocks
contributes twice. These counts retain multiplicity. For Hall's
inequalities, \(N_Z(Y)\) denotes the set of distinct blocks in \(Z\)
adjacent to some block of \(Y\). We use
\[
 d(Y)+j(Y)\leq 4|Y|.
\]
An ordinary block has exactly four incidences to other blocks.

Recall that a supply on a set of blocks selects at most one original
endpoint per block, includes an endpoint of each ordinary block, and
gives each selected endpoint a selected neighbour. In an assisted supply
a helpful endpoint may lack such a neighbour. When we propagate the
choices to a transversal, a selected endpoint in a nontrivial block
determines an entire selected lane.

Fix a set \(\Lambda\) of vertices permitted to lack support.
We say the choice at \(a\) succeeds if a transversal of \(M\) follows
all links, omits \(r\), selects \(a\), and gives each selected vertex
outside \(\Lambda\) a selected neighbour. This is \lean{Pairing.Reaches}.
A \emph{side} \(X\) for the ordered terminals \(a,b\) satisfies the
following conditions, as in \lean{Pairing.Side}.
\begin{enumerate}
\item The block of \(r\) is ordinary. The two residual neighbours of
\(r\) are the distinct vertices \(a,b\).
\item We have \([a],[b]\in X\), \([r]\notin X\), and \(d(X)=2\).
Every edge leaving \(X\) has outside endpoint \(r\).
\item The set \(\Lambda\) contains \(\bar r\) and all vertices whose
blocks lie outside \(X\cup\{[r]\}\).
\item If \(K\subseteq X\), \([a]\in K\) and \([b]\notin K\), then
\(d(K)\geq 3\).
\end{enumerate}

Here are the precise data of a \emph{stalled choice} at \(a\)
(\lean{Pairing.Stalled}). We have a side as above, no lane contains
a pair of mates, and the choice at \(a\) fails. The block \([a]\) is
ordinary. The residual edge \(ac\) has \([c]\in X\) and
\([c]\ne[a]\). Fix the seeds \(\bar r,a,c\), selecting their entire
lanes. Write
\[
 A=\mathcal B\setminus\{[r],[a],[c]\},\qquad
 L=\Lambda\cup N_G\bigl(\ell(\bar r)\cup\ell(a)\cup\ell(c)\bigr),
\]
where \(N_G\) takes the union of open neighbourhoods. The residual
problem on \(A\) has no assisted supply with helpful endpoints \(L\).
We have a minimal obstruction with attachments \(T\) and hard family
\(\mathcal F\), minimizing \(|T|+|\mathcal F|\) among the certificates
for this problem. Finally, its ambient loss set satisfies
\begin{align*}
 \mathcal L(A,L)
   &=\{(u,v)\in I(A,A^c):u\notin L\}\\
   &\subseteq \{(b,r)\}\cup C(a)\cup C(c),\qquad
       |\mathcal L(A,L)|\leq 5,\\
 C(x)&=\{(u,v):uv\in E(G)\setminus M,\quad
              v\in\ell(\bar x),\quad u\notin\ell(\bar x)\}.
\end{align*}
The bound \(|C(x)|\leq 2\) comes from the lane cut. Here
\(C(x)\) is defined before restricting its sources to \(A\).
The failure of the terminal choice concerns all the transversals in
the definition of success. Failure for one prescription alone would
not give that hypothesis.

Set \(D=\bigcup\mathcal F\). By the singleton conclusion for five
losses and minimality, \(T,D\) are disjoint subsets of \(A\) with
\[
 |D|=|T|+1,\qquad |N_D(Y)|\geq |Y|+1
 \quad(\varnothing\ne Y\subseteq T).
\]
The blocks of \(D\) are ordinary and independent, with no endpoint in
\(L\). Every neighbour in \(A\) of a member of \(D\) is in \(T\).
In particular no endpoint of \(D\) is adjacent to any seed.
These are the properties of \lean{Pairing.Stalled.slim}.
Both \(D\) and \(T\) lie in \(X\). Indeed, an outside block of \(D\)
would have permitted endpoints, since the root block was removed.
Each attachment has a neighbour in \(D\) by strict Hall, and an edge
out of \(X\) could only take it to the excluded root block.

Put \(R_0=A\setminus(T\cup D)\) and \(q=e(D,A^c)\). Counting at \(D\)
gives
\begin{equation}\label{eq:overlay-cap}
 4|T|+4=4|D|=e(D,T)+q,\qquad q\leq|\mathcal L(A,L)|\leq 5 .
\end{equation}
In particular \(e(T,D)\geq 4|T|-1\). Removing \(T\cup D\) removes
all \(q\) indicated losses. The only new losses can lead from \(R_0\)
to \(T\), since no edge joins \(R_0\) to \(D\). Hence
\[
 |\mathcal L(R_0,L)|
 \leq |\mathcal L(A,L)|-q+4|T|-e(T,D)
 =|\mathcal L(A,L)|-4\leq 1 .
\]
Thus \(R_0\) has assisted supply by the three-loss result. There is
no supply on \(T\cup D\), since combining it with this assisted supply
would solve the residual problem. See \lean{Pairing.Obstruction.spent}
and \lean{Pairing.Stalled.rejected}.

\subsection{The exterior and the other terminal}

Let
\[
 W=T\cup\{[a],[c]\},\qquad E=X\setminus(W\cup D).
\]
We call \(E\) the exterior of the first certificate within \(X\).
Here \(E\) denotes a set of blocks, and \(E(G)\) denotes the edges of
the original graph.

\begin{lemma}\label{lem:overlay-count}
We have \(d(E)\leq 2\) and \([b]\in W\cup D\).
\end{lemma}
\begin{proof}
The set \(X\setminus W\) is the disjoint union of \(D\) and \(E\),
with no edges between them. Consequently
\[
 4(|T|+1)+d(E)
 =d(X\setminus W)
 =d(W)+2-2e(W,X^c).
\]
Since \(|W|=|T|+2\), the incidence bound on \(W\) gives
\[
 d(E)+j(W)+2e(W,X^c)\leq 6 .
\]
The edge \(ac\) contributes twice to \(j(W)\), and \(ar\) contributes
to \(e(W,X^c)\). This proves the cut bound. If \([b]\in E\), the edge
\(br\) gives \(e(E,X^c)\geq 1\). Then
\(d(X\setminus E)=d(E)+2-2e(E,X^c)\leq 2\), contrary to the side
condition for \(X\setminus E\). This is the count in
\lean{Pairing.Stalled.ledger} and \lean{Pairing.Stalled.terminal_inside}.
\end{proof}

We use the following equality argument twice. Suppose a set \(B\) of
at most two ordered vertex pairs satisfies
\[
 I(D,A^c)\subseteq B\cup C(c).
\]
By \eqref{eq:overlay-cap} and \(e(T,D)\leq4|T|\), we have \(q\geq4\).
Thus \(q=4\), both sets on the right have size two, and their disjoint
union equals \(I(D,A^c)\). In particular, every source of a pair in
\(C(c)\) has block in \(D\). We also have \(e(T,D)=4|T|\), so every
edge from a block of \(T\) to a different block goes to \(D\).
Indeed \(e(T,D)\leq d(T)\leq 4|T|-j(T)\). This argument also
forces the pairs in \(B\) to be actual edges, even if introduced only
as candidates (\lean{Pairing.Stalled.saturated_cost}).

\begin{lemma}\label{lem:overlay-other}
If \([b]\notin D\), then \(b\in\ell(c)\), \(|C(c)|=2\), and every
\((u,v)\in C(c)\) has \([u]\in D\).
\end{lemma}
\begin{proof}
The pair \((b,r)\) cannot start in \(D\), so the equality argument
applies with \(B=C(a)\). By Lemma~\ref{lem:overlay-count} the block
of \(b\) lies in \(W\). It cannot belong to \(T\), since \(br\) would
lead to a different block outside \(D\). If \([b]=[a]\), ordinariness
and \(b\ne a\) imply \(b=\bar a\). This puts \((r,b)\) in \(C(a)\),
although \([r]\notin D\). Hence \([b]=[c]\). If \(b\in\ell(\bar c)\),
the same pair \((r,b)\) belongs to \(C(c)\), again impossible. The
two lanes partitioning \([c]\) now give \(b\in\ell(c)\), as in
\lean{Pairing.Stalled.other_end}.
\end{proof}

\subsection{The intersection of the two certificates}

Assume from now on that \(ab\notin E(G)\) and that there is also a
stalled choice at \(b\) on the same \(X\), with the same \(M,r,\Lambda\).
For this choice the residual edge is \(bd\), the seeds are
\(\bar r,b,d\), the residual and helpful sets are \(A',L'\), the
attachments are \(U\), and the hard family \(\mathcal F'\) has union
\(D'\). Use \(W',E'\) for its corresponding block sets. Since
\([b]\) is ordinary, membership \(b\in\ell(c)\) would imply \(b=c\),
contradicting the absence of \(ab\). Applying
Lemma~\ref{lem:overlay-other} in both directions gives
\[
 [b]\in D,\qquad [a]\in D'.
\]
This is \lean{Pairing.Stalled.either_terminal}. In particular the two
terminal blocks are distinct.

\paragraph{Two uses of strict Hall.}
We record the details for the pair \(T,D\). The same statements apply
to \(U,D'\). If \(R\subseteq T\), \(S\subseteq D\),
\(N_D(R)\subseteq S\), and \(|S|=|R|+1\), then \(T\setminus R\)
can be matched bijectively into \(D\setminus S\). Indeed, for each
nonempty \(Y\subseteq T\setminus R\),
\[
 |Y|+|R|+1\leq |N_D(Y\cup R)|
 \leq |N_{D\setminus S}(Y)|+|S|.
\]
The two remaining sides have equal size, so Hall applies. Each matched
pair contributes the endpoints of one real edge, yielding supply on
the remainder. It follows that \(R\cup S\) has no supply. The matching
argument includes \(R=\varnothing\), in which case one arbitrary
member of \(D\) has been set aside. See
\lean{Pairing.StrictAcross.leftover}.

In particular, no ordinary block in \(T\) can have both its endpoints
adjacent to vertices of a single block \(y\in D\). Otherwise set
\(y\) aside and match \(T\) to \(D\setminus\{y\}\). Whichever endpoint
the matching selects in that ordinary block, a neighbour in \(y\) can
be added to the supply. This is \lean{Pairing.StrictAcross.no_split}.

\begin{lemma}\label{lem:overlay-intersection}
Under the two stalled choices,
\[
 T\cap D'=U\cap D=\varnothing,\qquad
 I(\{[a]\},D)\subseteq\{(\bar a,\bar b)\}.
\]
The corresponding edge inclusion holds with the roles exchanged.
\end{lemma}
\begin{proof}
Put \(R=T\cap D'\) and \(R'=U\cap D\).
If a block in \(D'\) is adjacent to \(y\in D\), then
\(y\in\{[b]\}\cup R'\). Indeed, \([r]\notin D\) since \(D\subseteq X\).
Also \([d]\notin D\) because \(bd\) joins distinct blocks and
\([b]\in D\).
Unless \(y=[b]\), this places \(y\) in \(A'\), so the closure property
of \(D'\) puts \(y\) in \(U\). In particular
\[
 N_D(R)\subseteq S:=\{[b]\}\cup R'.
\]
For nonempty \(R\), strict Hall gives \(|R|\leq |R'|\), and the same
inequality holds for empty \(R\). By symmetry \(|R|=|R'|\).
Since \([b]\notin U\), we have \(|S|=|R|+1\). Thus \(R\cup S\)
has no supply. The strict inequality on nonempty subsets of \(R\)
continues to hold with neighbours restricted to \(S\).

Suppose \(R\ne\varnothing\). Every \(x\in R\) is ordinary because it
belongs to \(D'\). At least one of its two endpoints, say \(u\), has
both residual edges \(uv,uw\) leading to \(D\). Otherwise two distinct
incidences at \(x\) would miss \(D\), whereas
\(e(T,D)\geq4|T|-1\) allows at most one such incidence over all of
\(T\). Both destination blocks belong to \(S\).

In fact \([v]\ne[w]\). If their common block were \([b]\), neither
could be \(b\), since \(u\) belongs to a block of \(D'\) and \(b\)
is a seed for the second choice. Thus both would equal \(\bar b\),
contradicting \(v\ne w\). Any other common block lies in \(R'\).
It is ordinary as a member of \(D\), so \(w=\bar v\). This would give
both endpoints of an ordinary member of \(U\) a neighbour in the same
block \([u]\in D'\), contrary to the second use of strict Hall above.
Consequently \(u,v,w\) supply three distinct blocks. See
\lean{Pairing.paired_port} and \lean{Pairing.Stalled.fold_distinct}.

For completeness, these triples force supply on \(R\cup S\).
Choose a smallest nonempty \(Y\subseteq R\) with
\(|N_S(Y)|=|Y|+1\), which exists since \(R\) itself has equality.
Use the triple at any \(x\in Y\), with destination blocks \(y,z\).
If \(R\setminus\{x\}\) cannot be matched into
\(S\setminus\{y,z\}\), Hall gives a nonempty \(Z\subseteq R\setminus
\{x\}\) with \(|N_S(Z)\setminus\{y,z\}|<|Z|\). Strict surplus
forces \(|N_S(Z)|=|Z|+1\) and both \(y,z\in N_S(Z)\).
The two neighbourhoods therefore share at least two blocks, while
strict surplus on \(Y\cup Z\) gives
\[
 2\leq |N_S(Y)\cap N_S(Z)|\leq |Y\cap Z|+1 .
\]
Thus \(Y\cap Z\) is nonempty. Its neighbourhood lies in that
intersection, so strict surplus makes \(Y\cap Z\) another equality
set. It lacks \(x\), contradicting minimality. Hence the triple and
the matching supply \(R\cup S\), the required contradiction
(\lean{Pairing.strict_centres}). Both intersections are empty.

Finally \([a]\in D'\), so any edge from \([a]\) to \(D\) must go
to \([b]\). Neither \(a\) nor \(b\) can be its endpoint by the seed
exclusions for \(D\) and \(D'\), respectively. Both blocks are
ordinary. This proves the asserted inclusion
(\lean{Pairing.Stalled.overlay}).
\end{proof}

\paragraph{Equality at the two terminals.}
Every incidence of \(I(D,A^c)\) is a loss. If such an incidence lies
in \(C(a)\), its destination belongs to \([a]\), so the inclusion in
Lemma~\ref{lem:overlay-intersection} makes it \((\bar b,\bar a)\).
The equality argument now applies with
\(B=\{(b,r),(\bar b,\bar a)\}\). We obtain
\[
 \bar a\bar b\in E(G),\qquad
 |C(c)|=2,\qquad
 (u,v)\in C(c)\ \Longrightarrow\ [u]\in D .
\]
Every edge from a block of \(T\) to a different block goes to \(D\).
All three conclusions about \(c,D,T\) also hold for \(d,D',U\).
This is \lean{Pairing.Stalled.shared_cost}.

\subsection{Excluding a return through the exterior}

\begin{lemma}\label{lem:overlay-exterior}
There is no edge \(\bar a t\) with \([t]\in E\).
\end{lemma}
\begin{proof}
The key is to test an edge leaving the first certificate against
the second prescription. Write \(x=[a]\), so \(x\in D'\setminus E\).
First, \(E\subseteq A'\). Indeed, it avoids \([r]\) and \([b]\),
the latter because \([b]\in D\). It also avoids \([d]\), since the
edge \(bd\) would then join \(D\) to \(E\).

Put \(P_0=U\cap E\) and \(J=D'\cap E\). We claim
\[
 N_{D'}(P_0)\subseteq J\cup\{x\}.
\]
A neighbour under consideration lies in \(D'\subseteq X\). It cannot
lie in \(D\), since \(D\) has no edge to \(E\). It cannot lie in \(T\)
by Lemma~\ref{lem:overlay-intersection}, and it cannot equal \([c]\)
because \(ac\) joins distinct blocks and \(x\in D'\). The only
remaining possibility outside \(E\) is \(x\).
This proves \lean{Pairing.Stalled.exterior_neighbors} without any
assumption about the endpoint of a second exit from \(E\).

Each member of \(J\) is ordinary and \(J\) is independent. An edge
from \(J\) to another block still in \(E\) must lead to \(P_0\),
by \(E\subseteq A'\) and closure for \(D'\). Thus
\[
 4|J|=d(J)\leq 4|P_0|+d(E)\leq 4|P_0|+2 .
\]
This gives \(|J|\leq |P_0|\). For nonempty \(P_0\) the neighbourhood
inclusion and strict Hall give the reverse inequality. For empty
\(P_0\) the count already gives \(J=\varnothing\).
We conclude that \(|J|=|P_0|\) (\lean{Pairing.Thin.balance}).

Set aside \(P_0\) on the attachment side and \(J\cup\{x\}\) on the
independent side. Their sizes differ by one. The first use of strict
Hall above supplies
\[
 (U\setminus P_0)\ \cup\ \bigl(D'\setminus(J\cup\{x\})\bigr).
\]
The other residual blocks \(R'_0=A'\setminus(U\cup D')\) had at most
one loss with helpful set \(L'\). Removing \(E\) creates at most
\(d(E)\) new losses there, since a new loss must point into \(E\).
Consequently \(R'_0\setminus E\) has assisted supply by the three-loss
result. These disjoint supplies together give assisted supply with
helpful set \(L'\) on
\[
 (A'\setminus E)\setminus\{x\}.
\]
This is the step formalized by \lean{Pairing.Thin.peel}.

Now suppose that \(\bar a t\) is an edge with \([t]\in E\).
Keep the second prescription \(\bar r,b,d\), and additionally select
the lanes of \(\bar a\) and \(t\). These two new blocks are distinct
and both were in \(A'\). Their chosen endpoints support each other,
and all other selected vertices on a nontrivial lane have support
along a rail. The helpful set only grows, so the assisted supply
just constructed remains valid.

It remains to assist \(E\setminus\{[t]\}\). Among the at most two
edges leaving \(E\), the incidence \((t,\bar a)\) no longer starts
in this remainder. At most one loss can therefore lead outside \(E\).
For a loss pointing into \([t]\), its destination must belong to
\(\ell(\bar t)\), since every neighbour of \(\ell(t)\) now has help.
Such losses belong to \(C(t)\), of size at most two. The three-loss
result applies once more. The two remaining domains are disjoint and
cover all blocks still unfixed. Combining their assisted supplies and
propagating the fixed choices yields a transversal selecting \(b\)
and \(\bar r\), hence omitting \(r\), with every required support.
This contradicts the second failure. The extension is
\lean{Pairing.force_exterior}, and the contradiction is
\lean{Pairing.Stalled.exterior_contra}.
\end{proof}

\begin{proposition}[Return to the selected lane]\label{prop:overlay-returns}
For two stalled choices as above with \(ab\notin E(G)\), the edge
\(\bar a\bar b\) is residual. The other residual neighbour \(p\) of
\(\bar a\) belongs to \(\ell(c)\), and the other residual neighbour
of \(\bar b\) belongs to \(\ell(d)\).
\end{proposition}
\begin{proof}
We proved the adjacency of the mates by equality in the count at
\(D\). They belong to distinct blocks, so this edge is residual.
Let \(p\ne\bar b\) be the other residual neighbour of \(\bar a\).
Its block differs from \([a]\) since that block consists just of
\(a,\bar a\). The edge inclusion in
Lemma~\ref{lem:overlay-intersection} excludes \([p]\in D\).
If \([p]\notin X\), the outside endpoint must be \(p=r\). Then
\(\bar a\) is a residual neighbour of \(r\), and can be neither \(a\)
nor \(b\), a contradiction. Also \([p]\notin T\), since every edge
from \(T\) to a different block leads to \(D\), which excludes \([a]\).

By Lemma~\ref{lem:overlay-exterior}, \([p]\notin E\). The partition of
\(X\) now forces \([p]=[c]\). If \(p\in\ell(\bar c)\), the residual
edge gives \((\bar a,p)\in C(c)\), since \([a]\ne[c]\). Its source
would have to belong to a block of \(D\), again impossible. Hence
\(p\in\ell(c)\). Interchanging the two choices proves the assertion
at \(\bar b\) (\lean{Pairing.Stalled.returns}).
\end{proof}

\section{Changing the matching on one square}\label{sec:finish}

Continue with the double of $H$ and assume that $P=H-r$ is bridgeless.
Consider all perfect matchings containing the root bridge. A switch on an alternating square replaces its two matched edges by the other two edges.
It cannot remove the root bridge. For each new matching the two ordered sides are available again, and there is no flip.
We shall compare lanes before and after a switch, without identifying the two sets of blocks.

\begin{lemma}\label{lem:switch}
In a stalled choice at $a$ with edge $ac$, suppose $|C(c)|=2$ and every source in $C(c)$ has block in $D$.
For $p\in\ell(c)$ with $p\ne c$, switch at the first rail $cv$ of a shortest rail path from $c$ to $p$.
If the new block of $a$ is ordinary, the new lane of $c$ does not contain $p$.
\end{lemma}
\begin{proof}
Here bars denote old mates. The edge $ac$ goes outside $[c]$, so $cv$ is the only rail at $c$ and $\bar c\bar v$ the only one at $\bar c$.
There is a residual edge $\bar c t$ with $[t]\ne[c]$.
Indeed the omitted lane $\ell(\bar c)$ is a path of at least two vertices in the rail graph. Two residual edges leave it.
Since residual degrees are two, this uses up the full boundary allowance of the path, so both ends have an exit.
The one at $\bar c$ contributes $(t,\bar c)$ to $C(c)$. Its source block lies in $D$, outside the fixed blocks. This is \lean{Pairing.Stalled.switch_witness}.

The new matched edges are $cv,\bar c\bar v$. If $p=v$, the new mates $c,v$ cannot lie on the same lane.
Otherwise a further old rail $vw$ exists, $w\ne c$.
In the new matching $c\bar c$ is a rail. The only other candidate at $c$ is $ca$, ruled out by the new ordinariness of $[a]$.
The only other candidate at $\bar c$ is $\bar c t$. For this to be a rail, $\bar v$ would have to see the unchanged mate $\bar t$.
But the old residual neighbours of $\bar v$ are $\bar c,\bar w$, and $\bar t$ lies outside their block. The old mate $v$ lies in that block too.
Hence the new lane is exactly $\{c,\bar c\}$. The old lane did not contain $\bar c$.
See \lean{Pairing.switch_pair} and \lean{Pairing.switch_removes_exit}.
\end{proof}

\subsection{One permitted terminal}

\begin{proposition}\label{prop:directed}
There is a choice of $k$ marks in $P$ including $a$ which distinguishes its omissions and supports all its vertices except possibly $b$ if selected.
\end{proposition}
\begin{proof}
Permit the second copy and $b$. Begin with $ab$ matched if it is an edge.
Thus the other residual neighbour $c$ of $a$ besides $r$ is not $b$.
Assume no matching in our family reaches $a$. In the resulting stalled choice the block of $b$ cannot belong to $D$, since $b$ is permitted.
Lemma~\ref{lem:overlay-other} gives $b\in\ell(c)$ and the full charge hypothesis of Lemma~\ref{lem:switch}.
Switch towards $b$. The matching edge at $a$ stays fixed, because its old block was ordinary. The same $ac$ is still residual.
Another failure makes the new block of $a$ ordinary and again requires $b$ in the lane of $c$.
This contradicts Lemma~\ref{lem:switch}. Restrict the resulting transversal to the first interior.
See \lean{Pairing.Attempts.directed} and \lean{directed_choice}.
\end{proof}

\subsection{No permitted terminal}

Assume $ab$ is absent. Permit only the second copy. If some matching reaches $a$ or $b$, restriction gives state $\mathrm{O}$.
Suppose otherwise, for every matching in the family. Fix one and let $ac,bd$ be the two chosen residual edges away from the root.
Write $s=\bar a$ and $t=\bar b$.
Proposition~\ref{prop:overlay-returns} gives the edge $st$ and the other residual neighbour $p$ of $s$ in $\ell(c)$.
In fact $p=c$.

To prove the last assertion suppose $p\ne c$. Switch towards $p$ as in Lemma~\ref{lem:switch}.
The charge hypothesis was proved in the two-choice comparison.
The blocks of $a,b$ were ordinary, and the switch leaves both pairs unchanged. The first is outside $[c]$, and the second lies in $D$.
For the new matching, the two failures once again force $a,b$ to have ordinary blocks.
The two residual neighbours of $s$ remain $t,p$, so the same proposition places $p$ in the new lane of $c$, a contradiction.
Now $c$ has residual neighbours $a,s$ in the same ordinary block, distinct from $[c]$.
Neither edge can be a rail. By symmetry the other residual neighbour of $t$ is $d$ and its block is ordinary as well.
This is the argument of \lean{Pairing.Attempts.corner}.

\begin{lemma}\label{lem:prism}
Under these two failures the balloon has state $\mathrm{I}$.
\end{lemma}
\begin{proof}
In the first copy the triangles $a,s,c$ and $b,t,d$ meet the root through $a,b$ and are joined by $st$.
All seven displayed vertices are distinct.
Indeed $[a]$ and $[b]$ are distinct ordinary blocks and $c,d$ are outside both, since the opposite terminal belongs to the respective hard family.
If $c=d$, it would have four distinct neighbours $a,s,b,t$.
Only $c,d$ can have further edges out of the seven vertices.

Let $R$ be the remainder in $H$. Its size is even and its cut has size at most two.
The small-cut matching argument in Section~\ref{sec:activation} supplies a perfect matching on $R$, including when it is empty.
Complete it on $P$ by $ac,bd,st$, and use this matching in the double.
No rail crosses from $R$ to the seven vertices. In fact an edge from $R$ to $c$ would need an edge from the mate in $R$ to $a$, which has no such neighbour. The argument for $d$ uses $b$.

Thus $R$ consists of whole blocks and, with no help, has at most two losses.
Use Lemma~\ref{lem:certificate} and extend the supply by selecting lanes on those blocks.
The marked set in $R$ observes $R$ internally and has size $|R|/2$. The proof of Lemma~\ref{lem:rails} applies to omissions in $R$ because their mates lie there.
See \lean{Double.observe_side} and \lean{Prism.rest}.

Add the three marks $r,s,t$.
The traces of $a,b,c,d$ on those three marks are respectively
$\{r,s\},\{r,t\},\{s\},\{t\}$.
No vertex in $R$ sees any of these marks. The edge $st$ supports both inner marks, and the root alone may require external support.
The cost is $3+|R|/2=k$. This proves \lean{Prism.state}, yielding \lean{Double.stalled_prism} and \lean{Double.closed_neck}.
\end{proof}

\section{Joining the two choices across an interior bridge}\label{sec:inside}

Let $H$ be a connected bridgeless simple graph of order $2k+1$, with
root $r$ of degree two, neighbours $a,b$ of $r$, and every vertex other
than $r$ of degree three. Put $P=H-r$. An edge can be a bridge of $P$
even though it lies on a cycle of $H$. We use just one such edge.

\begin{lemma}
If $P$ has a bridge, then $H$ admits state $\mathrm{O}$. More precisely,
there is an LTD-set of $P$ of size $k$ meeting $\{a,b\}$.
\end{lemma}

\begin{proof}
Choose a nonempty set $A\subset V(P)$ of least cardinality among sets
with exactly one edge of $P$ leaving them. Such a set exists by taking
one side of a bridge. Write $B=V(P)\setminus A$, and let $xy$ be the
unique crossing edge, with $x\in A$ and $y\in B$. Each side contains a
neighbour of $r$, since otherwise $xy$ would still be a bridge of $H$.
After interchanging $a,b$ if necessary, we have $a\in A$ and $b\in B$.
Thus the edges leaving $A$ in $H$ are precisely $ar$ and $xy$.

We have $a\ne x$. Otherwise the third neighbour of $x$ belongs to
$A\setminus\{x\}$, and the edge to that neighbour is the only edge
leaving $A\setminus\{x\}$ in $H$. This contradicts bridgelessness.
Likewise $b\ne y$. This is the reason we can close each side by a new
edge without merging two incidences.

On $A\cup\{r\}$ take the induced graph of $H$ and add $xr$, obtaining
$H_A$. Define $H_B$ on $B\cup\{r\}$ by adding $yr$ in the same way.
Each graph is simple and has the original degree requirements at the
root and all other vertices. To check connectivity and bridgelessness
of $H_A$, identify all vertices outside $A$ with $r$, discarding edges
with both ends outside $A$. This gives exactly $H_A$. Walks project
to walks after stationary steps are deleted. Moreover, any cut of
$H_A$ can be oriented with $r$ outside its chosen side $C$. Then
$C\subseteq A$, and the cut has the same size in $H$ and $H_A$:
the edge $xy$ is represented by $xr$, and all other crossing edges
are unchanged. Thus a bridge in $H_A$ would give a bridge in $H$.
The same argument applies to $H_B$.

There is a stronger conclusion on the smaller side. The graph
$H_A-r=P[A]$ has no bridge. Indeed, a bridge there would cut off a
nonempty subset of $A$ avoiding $x$ with only one edge to the rest
of $A$. Since $xy$ is the sole exit from $A$ in $P$, this would
contradict minimality of $A$. We impose no corresponding condition
on $P[B]$.

Apply the directed choice to $H_A$ with ordered terminals $(a,x)$.
It gives $S\subseteq A$ with $2|S|=|A|$ and $a\in S$. Every omitted
vertex has a nonempty trace on $S$ in $P[A]$, and these traces are
pairwise distinct. Every selected vertex has a selected neighbour in
$A$, with the sole possible exception of $x$ if it is selected.
In particular, an omitted $x$ already has support. Now choose
$T\subseteq B$ of size $|B|/2$ as follows.
\begin{itemize}
\item If $x\in S$, use the assisted choice on $H_B$ with ordered
terminals $(y,b)$. It selects $y$ and permits only $y$ to require
external support. The edge $xy$ supports both of its ends.
\item If $x\notin S$, use the autonomous choice on $H_B$. It supplies
an LTD-set of $P[B]$, irrespective of whether $y$ is selected.
\end{itemize}
Here the root is omitted by all three choices. The hypothesis on
bridges of the root-deleted graph was needed only for the directed
choice.

Consequently $S\cup T$ totally dominates $P$. Within either side,
restriction of traces to the local marks recovers the old traces.
Suppose that omitted vertices $i\in A$ and $j\in B$ have the same
trace. Choose a neighbour of $i$ in $S$ and a neighbour of $j$ in
$T$. The former must also be adjacent to $j$, so it must be $x$.
The latter must be adjacent to $i$, so $i=x$. This would make $i$
both selected and omitted. Finally $a\in S$ supplies the required
neighbour of $r$, and $|S|+|T|=k$.
\end{proof}

The two applications have different hypotheses, recorded in
\lean{DirectedNoBridge} and \lean{AssistedChoice}. The geometry of
the closures is checked in \lean{PoleCut.bridgeless} and
\lean{PoleCut.interior}. The choices and their union are handled by
\lean{PoleCut.selections} and \lean{PoleCut.Choice.glue}, yielding
\lean{bridged_O_full}.

We have now proved the two-state assertion for every such $H$. In
the absence of an interior bridge, the adjacent-terminal case gives
$\mathrm{O}$, and the preceding argument for nonadjacent terminals
gives $\mathrm{O}$ or $\mathrm{I}$. With an interior bridge the lemma
above gives $\mathrm{O}$. This is \lean{terminal_states}.

\section{Lifting across a bridge and completing the induction}\label{sec:lift}

Let $G$ be a connected simple cubic graph of order $n\ge 8$. We say
that a set of marks \emph{observes} a set of vertices if each of
those vertices has a marked neighbour and the omitted vertices among
them have pairwise distinct traces. Adding marks preserves this
property on the same graph because intersecting the enlarged traces with the
old set of marks recovers the old traces.

\begin{lemma}[Lifting across a single exit]
Suppose the half-order bound holds for all connected simple cubic
graphs of orders at least eight and strictly less than $n$.
Let $B\subset V(G)$ have exactly one edge $rx$ to its complement,
where $r\in B$. If $H=G[B]$ admits state $\mathrm{O}$ or $\mathrm{I}$
at $r$, then $\gamma_t^L(G)\le n/2$.
\end{lemma}

\begin{proof}
The degree sum in $H$ is $3|B|-1$, so $|B|=2k+1$. Simplicity and
the degrees give $|B|\ge 5$. Let $S\subseteq B$ witness the state.
Thus $|S|\le k$ and $S$ observes $B\setminus\{r\}$. In state
$\mathrm{O}$ we have $r\notin S$ and $r$ has a neighbour in $S$.
In state $\mathrm{I}$ we have $r\in S$, possibly without a neighbour
in $S$. The lifting argument needs no further condition on $H$.

Write $N_G(x)=\{r,y,z\}$. The vertices $y,z$ lie outside $B$.
Put $U=V(G)\setminus(B\cup\{x\})$. We will usually select $x$,
together with $S$ and a set $D\subseteq U$. For this construction
it suffices that $D\cup\{x\}$ observes $U$ and that either $r\in S$
or $D$ meets $\{y,z\}$. Indeed, $x$ then has support, and $r$ sees
$x$. If $r$ is omitted, it is the only vertex of $B$ seeing $x$.
Every omitted vertex of $B$, including $r$ in state $\mathrm{O}$,
sees a member of $S$. No vertex of $U$ sees any member of $S$.
Thus both separation within $B$ and separation across the cut follow.
These facts are used in \lean{SingleExit.select_parent}.

\paragraph{Nonadjacent neighbours.}
Suppose $yz\notin E(G)$. Form $J$ on $U$ by adding the edge $yz$
to $G[U]$. This restores the degrees of $y,z$ and introduces no
multiple edge. Every component of $G[U]$ contains $y$ or $z$,
since these are the only vertices of $U$ adjacent to its complement.
Hence $J$ is connected and cubic, of order
\[
                         m=n-2k-2.
\]
First let $m\ge 8$. By induction take an LTD-set $D$ of $J$ with
$|D|\le m/2$.

If $r\in S$ or $D\cap\{y,z\}\ne\varnothing$, use
$S\cup D\cup\{x\}$. Each endpoint of the deleted edge $yz$ now sees
$x$, even if its only old marked neighbour was the opposite endpoint.
Among omitted vertices of $U$, only $y,z$ can see $x$. If exactly
one is omitted, $x$ distinguishes it from every other omitted vertex
of $U$. If both are omitted, neither loses a mark on deletion of
$yz$, and their two different traces both gain $x$. All other traces
in $U$ are unchanged. The preceding observation completes this lift.

Otherwise $r\notin S$ and $y,z\notin D$. Use
$S\cup D\cup\{r\}$, leaving $x$ unmarked. Removing $yz$ changes
no trace on $D$. State $\mathrm{O}$ gives support to $r$, and the
trace of $x$ is exactly $\{r\}$. Each omitted vertex of
$B\setminus\{r\}$ sees some member of $S$, and the omitted vertices
of $U$ have nonempty traces contained in $D$. Thus none has the
trace of $x$, and the two regions remain separated. Within
$B\setminus\{r\}$ one recovers the old traces by restriction to $S$.
In both lifts the number of marks is at most
\[
                         k+m/2+1=n/2.
\]
See \lean{Smooth.lift} and \lean{SingleExit.select_root}.

\paragraph{Small smoothed graphs.}
If $m<8$, simplicity and parity give $m=4$ or $6$. We give a
single construction for all the small graphs, including $K_4$ and
$K_{3,3}$, without invoking the half-order bound on $J$.
Mark $x$ and $S$. In $J$ mark $y$ and a neighbour $p\ne z$ of $y$.
At order four any such $p$ works. At order six first choose a vertex
$c$ outside the closed neighbourhood of $y$ and mark it too.
Choose $p$ adjacent to $c$ as well as to $y$. This is possible
because there are just two vertices outside the closed neighbourhood
of $y$, and among the three neighbours of $c$ at most one is the
other such vertex and at most one is $z$.

The $m/2$ marks in $J$ support one another by the edges $yp$ and,
when present, $pc$. Every omitted vertex of $J$ has a marked
neighbour there, since it has degree three and there are at most two
other omitted vertices. When $yz$ is removed, only $z$ can lose
a marked neighbour, and it gains $x$. It is the only omitted vertex
of $U$ seeing $x$. Among the other omitted vertices at most one is
a neighbour of $y$, since $p$ is selected and $z$ has been set aside.
At most one is a non-neighbour of $y$, by the choice of $c$ at order
six. The mark $y$ distinguishes these two possibilities and supports
$x$. This proves the same size bound, as in \lean{small_parent}.

\paragraph{Adjacent neighbours.}
Suppose $yz\in E(G)$. Retain $r$ and every vertex outside $B$,
delete $yz$, and add $ry,rz$. Call the resulting graph $J$.
The vertices $r,x$ are the adjacent centres of an induced diamond
with nonadjacent tips $y,z$. Neither new edge was present before.
The graph is simple, cubic and connected. Outside $B$ the route
$yxz$ replaces $yz$, and $r$ is adjacent to $x$. Its order is
$m=n-2k<n$.

To see that $m\ge 8$, let $R=V(J)\setminus\{r,x,y,z\}$. Each tip
has exactly one neighbour in $R$. These neighbours may coincide.
Thus $R$ is nonempty and $2|E(J[R])|=3|R|-2$, so $|R|$ is even.
Two vertices cannot span the two edges that this identity would
require. Hence $|R|\ge 4$.

Take an LTD-set $D'$ in $J$ of size at most $m/2$. At least one of
$x,r$ belongs to $D'$, since otherwise these two omitted vertices
have identical traces. If both tips are omitted, total domination
of the two centres forces both centres to be selected. Discard the
centres from $D'$ and, if neither tip was selected, add $y$.
The resulting set $D\subseteq U$ therefore satisfies
\[
             D\cap\{y,z\}\ne\varnothing,\qquad |D|\le |D'|-1.
\]
Return to $G$ and use $S\cup D\cup\{x\}$. The tips see $x$, and
at most one of them is omitted. It is distinguished from all
vertices of $R$ by $x$. No vertex of $R$ was adjacent to either
centre in $J$, and every old mark it saw is retained with precisely
the same adjacency. If $y$ was added, deleting this extra mark
from the traces on $R$ recovers their old values. Support and
separation on $R$ follow. The initial observation now applies, and
the number of marks is at most $k+1+|D'|-1\le n/2$.
This is \lean{Diamond.reduce}, completing \lean{terminal_lift}.
\end{proof}

\subsection*{A terminal balloon within the order bound}

The three-copy criterion gives an induction that preserves an upper
bound on the order of the graphs under consideration. The following
size estimate is the point where lack of a perfect matching is used.

\begin{lemma}
If $G$ has no perfect matching, it contains a terminal balloon on
a vertex set $B$ with $3|B|+1\le n$.
\end{lemma}

\begin{proof}
By Tutte's theorem there is a set $T$ such that $G-T$ has
$q>|T|$ odd components. Since $n$ is even, $q\ge |T|+2$.
Every odd component has odd edge boundary by the cubic degree sum.
If $\ell$ of them have boundary one, the other $q-\ell$ have
boundary at least three. All these boundary edges end in $T$, so
\[
              3|T|\ \ge\ \ell+3(q-\ell)
                 \ \ge\ 3|T|+6-2\ell .
\]
It follows that $\ell\ge 3$.

Choose a smallest nonempty vertex set $B$ in $G$ with exactly one
edge $rx$ leaving it, $r\in B$. Connectivity of $G$ forces $G[B]$
to be connected. An internal bridge would cut off a smaller such
set on the side avoiding $r$. Thus $G[B]$ is a terminal balloon.
Each of the $\ell$ components counted above has at least $|B|$
vertices. They are disjoint, and the endpoint in $T$ of any one
of their boundary edges lies outside all of them. This gives
$3|B|+1\le n$, as claimed in \lean{exists_short_balloon}.
\end{proof}

\begin{proposition}
For every integer $N\ge 0$, the half-order bound for all connected
simple cubic graphs of orders from $8$ through $N$ is equivalent
to the bound for all graphs of order at most $N$ formed from three
copies of the same terminal balloon by joining their roots to a
new common centre.
\end{proposition}

\begin{proof}
Every graph in the second class is connected, simple and cubic,
of order at least eight. This proves one implication. Conversely,
assume the bound for those three-copy graphs, and suppose $G$ is a
counterexample of smallest order $n$ in the stated range.
The perfect-matching case proved earlier excludes a perfect matching
in $G$. Take the terminal balloon $H=G[B]$ from the last lemma.
The three-copy graph of $H$ has order $3|B|+1\le n\le N$.
It satisfies the bound by the test hypothesis, even if its order
equals $n$. By \lean{Star.half_iff_state}, $H$ has state
$\mathrm{O}$ or $\mathrm{I}$. Minimality permits the single-exit
lift, a contradiction. This proves \lean{bounded_star_iff}.
\end{proof}

\begin{proof}[Completion of the main theorem]
For every terminal balloon the two-state assertion has been proved
above. The forward construction from a state in
\lean{Star.half_iff_state} therefore gives the half-order bound for
every three-copy graph. Taking $N=n$ in the proposition yields
\[
                         \gamma_t^L(G)\le n/2
\]
for every connected simple cubic graph of order $n\ge 8$.
The final statement in terms of open neighbourhoods is
\lean{henning_loewenstein}.
\end{proof}

\section{Scope and verification}\label{sec:verification}

\subsection{Limits of the local constructions}

The distinct roles of the exceptional examples matter.
The twisted ladder rules out \emph{every} transversal of one specified matching, although the graph has a solution.
A graph need not have a perfect matching at all. For example, take three copies of a $K_4$ with one edge subdivided, join the subdivision vertices to one centre, and observe that each odd arm would have to use its unique exit in any perfect matching.
The seven-vertex example of Section~\ref{sec:intro} forces the use of the second boundary state.

The number three in the loss guarantee is exact for the assisted-supply problem. In an ordinary block without help, considered alone, there are four losses. One must select one of its two vertices and cannot select its mate, so no internal supply is possible.
This occurs for the spoke matching of the Petersen graph, as in \lean{Petersen.threshold}.
The proof for larger losses uses the arrangement of the boundary incidences. The numeric loss count alone cannot give that stronger guarantee.

\subsection{Formal statement and evidence}

The main declaration is \lean{henning_loewenstein}. Its hypotheses are a finite vertex type, a connected simple graph, equality of every open neighbourhood cardinality to three, and order at least eight.
Its conclusion quantifies over a set $D$, requires nonempty intersections with every open neighbourhood, and asserts injectivity of $v\mapsto N_G(v)\cap D$ on the complement of $D$.
It bounds $|D|$ by the natural-number quotient $n/2$.

The library separately proves \lean{statement_fidelity} for the passage from finite sets to ordinary sets.
A separate file derives the equivalent witness formulation. For any two distinct omissions there exists a marked vertex adjacent to exactly one of them.
The dependencies of the main theorem are propositional extensionality, classical choice and quotient soundness.
The proof uses Lean 4.37.1 with a pinned revision of mathlib.
The \href{https://github.com/Spacetime-Research-Lab/cubic-ltd/tree/ac37859aa3a76755f530efdbbb6734e0f441fd9b}{formal proof at commit \texttt{ac37859aa3a7}} includes a standalone statement for comparison.
The \texttt{CubicLTDPalomar.half\_order} declaration in \texttt{Solution.lean} restates Theorem~\ref{thm:main} and invokes \lean{henning_loewenstein}.
The \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/53518395763}{Palomar mechanical verification run} passed for this declaration and commit on 3 January 2027. Its scope is the main theorem. It does not certify the other statements of the paper individually.
The kernel checks the formal derivation. The English exposition remains open to review.
No enumeration of cubic graphs is needed. The finite examples in this paper illustrate the scope of the proof.

\subsection{Contributions and status}

Maxim Tverdov proposed the research direction, including the use of repeating pieces at different scales, and coordinated the investigation.
OpenAI ChatGPT and Codex agents developed the mathematical arguments, searched the literature, implemented the Lean proof and drafted the exposition.
Anthropic Claude attempted the problem independently, searched for counterexamples and reviewed an earlier manuscript. The local proof subsequently changed.
The author has checked and understood parts of this work. The text is primarily AI-generated. No priority or independent human expert review is claimed.

\end{document}